\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\Ball}{\mathbb B}
\newcommand{\RootSet}{\mathcal Q}
\newcommand{\Dens}{\mathcal S}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\linimage}{im}
\DeclareMathOperator{\proj}{pr}

\title{A sharp bound on holes in the quadratic numerical range of $3\times3$ matrices}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For the decomposition $\CC^3=\CC^2\oplus\CC$, we prove that the quadratic
numerical range has at most three bounded complementary components.
An explicit matrix attains the bound, as does every complex matrix
within entrywise maximum distance $1/256$ of it. The proof gives a
general formula for the union of the roots of monic quadratics whose
coefficients depend affinely on a compact convex parameter set in a
finite-dimensional real vector space.
If the set of parameters giving a double root has $k$ connected
components, the root set has $\max\{0,k-1\}$ holes. The formula applies
to monic quadratic matrix polynomials of every size. On the
three-dimensional ball we reduce the component count to sign tests
and real root isolation for univariate polynomials of degree at most
eight. We give an example in which all eight roots are real and simple.
\end{abstract}

\section{Introduction}

Fix the decomposition $\CC^3=\CC^2\oplus\CC$ and write
\[
 T=\begin{pmatrix}A&b\\ c^*&d\end{pmatrix},
 \qquad A\in M_2(\CC),\quad b,c\in\CC^2,\quad d\in\CC .
\]
The quadratic numerical range of $T$ for this decomposition is
\begin{equation}\label{eq:qnr}
 Q(T)=\bigcup_{\substack{x\in\CC^2\\ \|x\|=1}}
 \sigma\begin{pmatrix}x^*Ax&x^*b\\ c^*x&d\end{pmatrix},
\end{equation}
where the star denotes conjugate transpose and $\sigma$ denotes the
spectrum. The phase of a unit vector in the second summand only
changes the compression by a unitary similarity. We call a bounded
connected component of $\CC\setminus K$ a \emph{hole} of a compact
set $K\subseteq\CC$. Let $h(K)$ be the number of such components and
put $h(T)=h(Q(T))$.

The quadratic numerical range provides spectral enclosures that
retain information about the blocks of an operator
\cite{LMMT}. For example, projecting an eigenvalue equation for $T$
onto the directions of the two components of an eigenvector shows
that $\sigma(T)\subseteq Q(T)$. If one component vanishes, its
direction can be chosen arbitrarily. The set $Q(T)$ can be
disconnected, and even a connected range can have holes.
Liechti and Tretter
\cite[Proposition~2.5]{LT} exhibited a matrix for which
\eqref{eq:qnr} is the unit circle. Their constructions with growing
numbers of holes use decompositions into at least three blocks.
We determine the largest possible number for the fixed block sizes
in \eqref{eq:qnr}.

\begin{theorem}\label{thm:main}
For the decomposition $\CC^2\oplus\CC$,
\[
 \max_{T\in M_3(\CC)} h(T)=3 .
\]
More precisely, let
\begin{equation}\label{eq:T0}
 T_0=\begin{pmatrix}
  0&-4&0\\
  0&0&1\\
  -1&0&0
 \end{pmatrix}.
\end{equation}
Then $h(T)=3$ whenever
$\|T-T_0\|_{\max}:=\max_{i,j}|(T-T_0)_{ij}|\le 1/256$.
In particular, the maximum is attained on a nonempty open subset
of $M_3(\CC)$.
\end{theorem}

Jacob, Vorberg and Wyss \cite{JVW} study the numerical approximation
of the quadratic numerical range. Counting holes from an approximation
requires deciding whether a narrow passage joins two regions of the
complement. A related algebraic approach studies the boundary of the
numerical range of a matrix polynomial. The characteristic polynomial
in \eqref{eq:qnr} is $x^*P_T(z)x$, where
\begin{equation}\label{eq:PT}
 P_T(z)=(z-d)(zI_2-A)-bc^* .
\end{equation}
For a $2\times2$ matrix polynomial of degree $m$ whose numerical
range differs from the plane, Nakazato and Psarrakos
\cite[Theorem~17]{NP} give degree bounds for the relevant algebraic
curves. If the range has empty interior, it lies on a curve of degree
at most $2m$. Otherwise it is a union of two closed sets, one lying
on such a curve and the other having boundary on a curve of degree
at most $4m$.

Our approach counts connected components in the parameter space of
the coefficients. The key set consists of the parameters at which
the two roots coincide.

\begin{theorem}[Discriminant formula]\label{thm:formula}
Let $B$ be a nonempty compact convex subset of a finite-dimensional
real Euclidean space, and let $s,\beta\colon B\to\CC$ be real-affine.
Define
\begin{gather}
 q(u,z)=z^2-2s(u)z+\beta(u)=(z-s(u))^2-F(u),
 \qquad F=s^2-\beta, \label{eq:quad}\\
 \RootSet=\{z\in\CC:q(u,z)=0\ \text{for some }u\in B\},
 \qquad D=F^{-1}(0). \label{eq:sets}
\end{gather}
Then $\RootSet$ is compact. If $D$ has $k$ connected components, then
\begin{equation}\label{eq:holes}
 h(\RootSet)=\max\{0,k-1\}.
\end{equation}
Here $k=0$ for $D=\varnothing$, and an infinite count on either
side is understood as $+\infty$.
\end{theorem}

Two projections of the incidence set $q(u,z)=0$ explain the formula.
For fixed $z$ the parameters form a convex set. For fixed $u$ there
are two roots, except over $D$, where there is one. A path between
two components of $D$ suggests a cycle obtained by taking both lifts
of each portion of the path outside $D$.
With coefficients in $\Ftwo$, the sum of the lifts is independent of
their ordering. We make this argument on finite complexes by
identifying the roots over successively smaller neighborhoods of $D$.
This also deals with arbitrary compact convex $B$, for which no
triangulation compatible with $D$ is assumed.

Section~\ref{sec:reduction} applies Theorem~\ref{thm:formula} to
matrix polynomials. Section~\ref{sec:count} gives an exact counting
procedure on the three-dimensional ball. Section~\ref{sec:sharp}
proves Theorem~\ref{thm:main} and locates a point in each hole of
$Q(T_0)$. Section~\ref{sec:topology} proves the discriminant formula.

\section{From matrix polynomials to affine coefficients}\label{sec:reduction}

For a matrix polynomial $P$ of size $n$, its numerical range
\cite{LR} is
\[
 W(P)=\{z\in\CC:x^*P(z)x=0\ \text{for some unit }x\in\CC^n\}.
\]
The density matrices form the compact convex set
\[
 \Dens_n=\{\rho\in M_n(\CC):\rho=\rho^*\ge0,\ \tr\rho=1\}
\]
in the real vector space of Hermitian matrices.

\begin{corollary}\label{cor:poly}
Let $P(z)=z^2I_n+zA_1+A_0$, where $A_1,A_0\in M_n(\CC)$ and $n\ge1$.
If $k$ is the number of connected components of
\[
 \bigl\{\rho\in\Dens_n:
    (\tr(\rho A_1))^2=4\tr(\rho A_0)\bigr\},
\]
then $h(W(P))=\max\{0,k-1\}$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:formula} to $q(\rho,z)=\tr(\rho P(z))$.
It suffices to show that every root obtained in this way has a
rank-one witness. Fix $z$ and suppose $\tr(\rho P(z))=0$ with
$\rank\rho=r\ge2$. The Hermitian matrices supported on $\linimage\rho$
form a real vector space of dimension $r^2>3$. Hence there is a
nonzero such matrix $H$ with $\tr H=0$ and $\tr(HP(z))=0$.
The first condition forces $H$ to have a negative eigenvalue.
Since $\rho$ is positive definite on its range, the set of $t\ge0$
with $\rho+tH\ge0$ is a closed interval with a positive finite right
endpoint. At that endpoint the rank drops, since positive definiteness
on $\linimage\rho$ would allow an extension. Both trace constraints are
preserved. Iteration gives a witness $xx^*$ with $\|x\|=1$.
Conversely every such witness belongs to $\Dens_n$.
\end{proof}

For $n=2$ the parameter set has a particularly simple geometry. Put
\begin{equation}\label{eq:ball}
 \Ball=\{(w,t)\in\CC\times\RR:|w|^2+t^2\le1\},\qquad
 \rho(w,t)=\frac12\begin{pmatrix}1+t&\bar w\\ w&1-t\end{pmatrix}.
\end{equation}
The trace is one and the determinant is $(1-|w|^2-t^2)/4$.
Thus \eqref{eq:ball} gives an affine bijection of $\Ball$ onto
$\Dens_2$ with the sphere corresponding to the rank-one matrices.
For each fixed $z$, the linear part of $\tr(\rho(w,t)P(z))$ has a
nontrivial kernel as a map from $\RR^3$ to $\RR^2$. Moving along a
kernel line carries an interior zero to a zero on the sphere.

For $P_T$ in \eqref{eq:PT}, expansion of the determinant in
\eqref{eq:qnr} gives $Q(T)=W(P_T)$. With $u=(w,t)$ and $\rho=\rho(u)$,
the coefficients of $q_T(u,z)=\tr(\rho P_T(z))$ satisfy
\begin{gather}
 2s_T(u)=d+\tr(\rho A), \qquad
 \beta_T(u)=\tr\bigl(\rho(dA-bc^*)\bigr), \label{eq:coeff}\\
 F_T(u)=\frac14\bigl(\tr(\rho A)-d\bigr)^2+\tr(\rho bc^*).
 \label{eq:FT}
\end{gather}
Consequently the only component count needed for $h(T)$ is that of
$D_T=\{u\in\Ball:F_T(u)=0\}$.

\section{Counting components on the ball}\label{sec:count}

We identify $\CC$ with $\RR^2$ and take all ranks of affine maps to
mean the real ranks of their linear parts.

\begin{proposition}\label{prop:four}
Let $B=\Ball$ in Theorem~\ref{thm:formula}. Then $D$ has at most four
connected components. If $s$ has rank at most one, the bound is two.
For real algebraic input data the exact count can be obtained by
arithmetic and comparisons over the real algebraic numbers and
univariate real root isolation in degree at most eight.
\end{proposition}

\begin{proof}
For a real polynomial $p$ positive near both ends of the real line,
let $n(p)$ denote the number of components of $\{x:p(x)\le0\}$.
Each nondegenerate interval uses two distinct endpoint roots, and
each singleton uses a root of multiplicity at least two. Thus
\begin{equation}\label{eq:np}
 n(p)\le \tfrac12\deg p .
\end{equation}
The exact count follows by ordering the distinct real roots,
including each of them, and joining consecutive roots precisely
when $p$ is negative between them. This prescription also gives zero
when there are no roots.

\medskip
\noindent\textit{Rank zero.}
If $s$ is constant then $D$ is the intersection of the ball with
an affine solution set. It is empty or convex. For a consistent
system it suffices to compare the norm of the minimum-norm solution
with one.

\medskip
\noindent\textit{Rank one.}
Take orthonormal coordinates $(x,y)\in\RR\times\RR^2$ in which the
equation $F=0$ takes the form
\[
 H(x):=(s_0+vx)^2-\beta_0-\ell x=Ly ,
\]
where $v\ne0$ and $L\colon\RR^2\to\CC$ is real-linear.
If $H(\RR)$ is not contained in $\linimage L$, there is a real-linear
functional annihilating $\linimage L$ whose composition with $H$ is a
nonzero polynomial. It has at most two real roots, the only
candidates for $x$. For each candidate we check consistency and
whether the minimum-norm solution satisfies the ball constraint.
Each feasible fiber is convex, and distinct feasible values of $x$
give distinct components.

Otherwise invert $L$ on $(\ker L)^\perp$ onto $\linimage L$ to obtain
the minimum-norm solution $y_0(x)$. Its coordinates are polynomials
of degree at most two. The projection of $D$ onto the $x$-axis is
exactly the nonpositive set of
\[
 p(x)=x^2+\|y_0(x)\|^2-1 .
\]
Over each of its components the graph of $y_0$ is connected and
meets every convex fiber. Hence $k=n(p)\le2$ by \eqref{eq:np}.

\medskip
\noindent\textit{Rank two.}
Let $e$ be a unit vector spanning the kernel of the linear part of
$s$. The restriction of $s$ to $e^\perp$ has an affine inverse
$U\colon\CC\to e^\perp$, where we use the affine extension of $s$
to $\RR^3$. With $\zeta=s(u)$, write $u=U(\zeta)+te$. Every
real-linear map from $\CC$ to $\CC$ is a complex linear combination
of $\zeta$ and $\bar\zeta$. Thus $D$ is described by
\begin{equation}\label{eq:normal}
 \zeta^2=\gamma+\lambda\zeta+\mu\bar\zeta+\nu t,\qquad
 \|U(\zeta)\|^2+t^2\le1
\end{equation}
for some $\gamma,\lambda,\mu,\nu\in\CC$.

\smallskip
\noindent\textit{Case $\nu=0$.}
Each solution $\zeta$ with $\|U(\zeta)\|\le1$ gives one interval
of $t$, possibly a point. If $\mu=0$, a complex quadratic supplies
at most two candidates. Suppose $\mu\ne0$. Choose $\alpha$ with
$\alpha^3=\mu|\mu|^2$, so that $\alpha^2=\mu\bar\alpha$. The change
$\zeta=\lambda/2+\alpha Z$ gives
\[
 Z^2-\bar Z=a+ib,\qquad
 a+ib=\frac{\gamma+\lambda^2/4+\mu\bar\lambda/2}{\alpha^2},
 \qquad a,b\in\RR .
\]
For $Z=x+iy$ the equations are
\[
 x^2-y^2-x=a,\qquad (2x+1)y=b .
\]
If $b\ne0$, the possible $x$ are the real roots of
\begin{equation}\label{eq:harmonic}
 (x^2-x-a)(2x+1)^2-b^2=0 ,
\end{equation}
and $y=b/(2x+1)$ is uniquely determined. If $b=0$, the lines $y=0$
and $x=-1/2$ each give at most two points by the first equation.
Count a common point only once. In both cases the feasible values
of $\zeta$ form a finite set of cardinality at most four. The
projection of a connected set to this finite set is constant, so
each feasible value gives exactly one component.

\smallskip
\noindent\textit{Case $\nu\ne0$.}
Set $\zeta=\sqrt{\nu}\,(x+iy)$ with either choice of the square
root. Solving \eqref{eq:normal} for $t$ gives $(x+iy)^2$ plus a
complex-valued real-affine function of $(x,y)$. Since $t$ is real,
the imaginary part $2xy+px+qy+r$ must vanish, with $p,q,r\in\RR$.
Set $X=x+q/2$, $Y=y+p/2$ and $\kappa=pq/4-r/2$. In these coordinates
the equations become
\begin{align}
 XY&=\kappa,\qquad t(X,Y)=X^2-Y^2+l(X,Y), \label{eq:hyp}\\
 M(X,Y)&:=\|U(\zeta(X,Y))\|^2+t(X,Y)^2-1\le0, \label{eq:M}
\end{align}
where $l$ is real-affine. Projection onto $(X,Y)$ is a homeomorphism
from $D$ to this portion of the conic, with inverse given by the
graph in \eqref{eq:hyp} and the affine change of coordinates.

If $\kappa=0$, the conic is the union of the axes. Both
$p_1(X)=M(X,0)$ and $p_2(Y)=M(0,Y)$ are monic quartics.
The two closed subsets of the axes meet only if the origin is
feasible, in which case exactly one component from each axis is
joined there. Thus
\begin{equation}\label{eq:axes}
 k=n(p_1)+n(p_2)-\mathbf{1}_{\{M(0,0)\le0\}}\le4 .
\end{equation}
If $\kappa\ne0$, put $Y=\kappa/X$ and define
\begin{equation}\label{eq:octic}
 p_8(X)=X^4 M(X,\kappa/X).
\end{equation}
The extreme powers in $t(X,\kappa/X)$ are $X^2$ and
$-\kappa^2/X^2$, whereas the powers in $U(\zeta(X,\kappa/X))$
range from $-1$ to $1$. Hence $p_8$ is monic of degree eight with
constant term $\kappa^4>0$. Its nonpositive set excludes $X=0$,
and projection onto $X$ identifies the feasible set on \emph{both}
branches with this one subset of the real line. We conclude that
$k=n(p_8)\le4$.

For algebraic data all coordinate choices can be made over the
real algebraic numbers. In particular, a cube root used above can
be found by solving $4u^3-3|\mu|^2u=\Re(\mu|\mu|^2)$ for its real
part $u$, then testing the two signs of
$\sqrt{|\mu|^2-u^2}$ for its imaginary part when $|u|\le|\mu|$.
The image test in rank one amounts to checking the coefficients of
$H$ modulo $\linimage L$. All interval counts use only real root isolation
and signs between successive roots, as in \eqref{eq:np}.
This proves the asserted reduction.
\end{proof}

\begin{corollary}\label{cor:size2}
For $A_0,A_1\in M_2(\CC)$ the numerical range of
$z^2I_2+zA_1+A_0$ has at most three holes. In particular $h(T)\le3$
for every $T\in M_3(\CC)$.
\end{corollary}

\begin{proof}
Use \eqref{eq:ball} in Corollary~\ref{cor:poly} and apply
Proposition~\ref{prop:four}. The last assertion follows from
\eqref{eq:PT}.
\end{proof}

\begin{remark}
For a matrix $T$ with algebraic entries, first form \eqref{eq:coeff}
and determine the rank of $s_T$. In rank two, compute $\nu$ in
\eqref{eq:normal}. If $\nu=0$, count the feasible candidates given
by \eqref{eq:harmonic} or the corresponding quadratic equations.
If $\nu\ne0$, form the conic in \eqref{eq:hyp}--\eqref{eq:M} and
use \eqref{eq:axes} for $\kappa=0$ and \eqref{eq:octic} otherwise.
Once $k$ is known, return $\max\{0,k-1\}$.
Standard real root isolation algorithms can be used for the
univariate steps \cite{BPR}. The degree bound concerns the polynomials
over the working coefficient field. It does not bound the bit cost of
arithmetic in that field. In particular, the tests $\nu=0$ and
$\kappa=0$ are exact equality tests. The next section gives a uniform
certificate for a family of inputs without having to decide these
equalities for each member.
\end{remark}

\section{An extremal matrix and a uniform perturbation bound}\label{sec:sharp}

\subsection{Four components of the discriminant}

For $T_0$ in \eqref{eq:T0}, we have $\tr(\rho A_0)=-2w$ and
$\tr(\rho b_0c_0^*)=-\bar w/2$, where the subscript $0$ denotes
the blocks of $T_0$. Thus
\begin{equation}\label{eq:q0}
 q_{T_0}(u,z)=z^2+2wz+\bar w/2,\qquad
 F_0(u):=F_{T_0}(u)=w^2-\bar w/2 .
\end{equation}
If $w\ne0$, the equation $w^2=\bar w/2$ gives $|w|=1/2$ and then
$w^3=1/8$. The complete set of solutions in the $w$-plane is
\[
 \mathcal A=\{0\}\cup\{\omega/2:\omega^3=1\}.
\]
Over each $a\in\mathcal A$ the entire chord
$\{(a,t):|t|\le\sqrt{1-|a|^2}\}$ occurs. These four chords are
the components of $D_{T_0}$, since a connected subset projects to a
single point of $\mathcal A$. Theorem~\ref{thm:formula} gives
$h(T_0)=3$.

\subsection{Persistence of the four components}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Corollary~\ref{cor:size2} gives the upper bound. In view of
\eqref{eq:holes}, it remains to separate four nonempty parts of
$D_T$ for every $\|T-T_0\|_{\max}\le\eta:=1/256$.
Put $E=F_T-F_0$. We first bound $E$ uniformly on $\Ball$.

For $\rho\in\Dens_2$, diagonalizing $\rho$ gives
$|\tr(\rho H)|\le\|H\|_{\mathrm{op}}$ for every $H\in M_2(\CC)$.
The quantity $\tr(\rho A)-d$ in \eqref{eq:FT} starts at $-2w$
and changes by at most $3\eta$, because
$\|\Delta A\|_{\mathrm{op}}\le\|\Delta A\|_{\mathrm F}\le2\eta$
and $|\Delta d|\le\eta$. Here $\|\cdot\|_{\mathrm F}$ is the
Frobenius norm. Both $b_0$ and $c_0$ have norm one, and their
increments have norms at most $\sqrt{2}\eta$. It follows that
\begin{align*}
 \|bc^*-b_0c_0^*\|_{\mathrm{op}}
 &\le \|\Delta b\|\|c_0\|+\|b_0\|\|\Delta c\|
        +\|\Delta b\|\|\Delta c\|\\
 &\le 2\sqrt{2}\eta+2\eta^2 .
\end{align*}
Factoring the difference of the squares in \eqref{eq:FT} gives
\begin{equation}\label{eq:uniform}
 \sup_{\Ball}|E|
 \le \frac{(4+3\eta)3\eta}{4}+3\eta+2\eta^2
 <\frac1{40}.
\end{equation}

Set $R=1/16$. For $a\in\mathcal A$ and $w=a+h$ write
\[
 F_0(a+h,t)=L_a h+h^2,\qquad L_a h=2ah-\bar h/2 .
\]
As $2|a|$ is zero or one, $|L_a h|\ge |h|/2$. In particular,
$L_a$ has a real-linear inverse of norm at most two. On the part
of the cylinder $|w-a|=R$ in $\Ball$,
\begin{equation}\label{eq:wall}
 |F_0(w,t)|\ge R/2-R^2=\frac7{256}>\frac1{40}.
\end{equation}
By \eqref{eq:uniform} no zero of $F_T$ lies on this wall.

We next find a zero inside each cylinder on the slice $t=0$.
For $|w-a|\le R$ and $|v|=1$, the centered difference
\[
 \partial_v E(w,0)
 =2\bigl(E(w+v/4,0)-E(w-v/4,0)\bigr)
\]
is exact since $E$ has real degree at most two. Both evaluations
are in $\Ball$ since $|w|+1/4\le 1/2+R+1/4<1$. By
\eqref{eq:uniform}, integration along segments gives a Lipschitz
constant at most $4/40$ for $E(\cdot,0)$ on this disk.
The map
\[
 \Phi_a(h)=-L_a^{-1}\bigl(h^2+E(a+h,0)\bigr)
\]
therefore satisfies, for $|h|,|h'|\le R$,
\begin{align*}
 |\Phi_a(h)|&\le 2(R^2+1/40)<R,\\
 |\Phi_a(h)-\Phi_a(h')|&\le 2(2R+4/40)|h-h'|
                       =\tfrac9{20}|h-h'|.
\end{align*}
The contraction mapping theorem gives a fixed point with $|h|<R$,
equivalently a zero $F_T(a+h,0)=0$.

Distinct centers in $\mathcal A$ are at distance at least $1/2>2R$.
If a connected subset of $D_T$ met two of the open cylinders,
the continuous function $(w,t)\mapsto |w-a|$ for the first center
would take the value $R$ on that subset. This contradicts
\eqref{eq:uniform} and \eqref{eq:wall}. Hence $D_T$ has at least
four components, and Proposition~\ref{prop:four} gives exactly four.
Theorem~\ref{thm:formula} gives $h(T)=3$ on the whole closed ball.
Its interior is open in the space of all nine complex entries.
\end{proof}

\subsection{Eight simple real roots near the extremal matrix}

The degree-eight polynomial in the conic test can use all of its
roots as endpoints of feasible intervals. To see this, replace
the $(1,3)$ entry of $T_0$ by $i\delta$, where $0<\delta\le1/256$,
and denote the resulting matrix by $T_\delta$. By \eqref{eq:FT},
\[
 F_{T_\delta}(w,t)=w^2-\bar w/2-i\delta(1+t)/2 .
\]
Writing $w=x+iy$ and taking real and imaginary parts gives
\[
 (x-1/4)^2-y^2=1/16,\qquad
 \delta t=(4x+1)y-\delta .
\]
Put $X=x-1/4+y$ and $Y=x-1/4-y$. Then $XY=1/16$ and
$\delta t=X^2-Y^2+X-Y-\delta$. With $Y=1/(16X)$, let
\begin{equation}\label{eq:perturbed-octic}
 \begin{split}
 p_\delta(X)=X^4\biggl[&
   (X^2-Y^2+X-Y-\delta)^2\\
 &+\delta^2\biggl(\Bigl(\frac14+\frac{X+Y}{2}\Bigr)^2
          +\Bigl(\frac{X-Y}{2}\Bigr)^2-1\biggr)\biggr].
 \end{split}
\end{equation}
This is a monic polynomial of degree eight with constant term
$16^{-4}$. It equals $\delta^2 X^4(|w|^2+t^2-1)$ along the
parametrized curve. Thus its nonpositive set is homeomorphic to
$D_{T_\delta}$. By the preceding proof there are four components,
each containing a point with $t=0$ and $|w|<1$. Consequently
each component contains a point where $p_\delta<0$. The four
nondegenerate compact intervals have eight distinct endpoints,
so all eight roots are real and simple.

At $\delta=0$ the polynomial in \eqref{eq:perturbed-octic} becomes
\[
 \bigl[(X^2-1/16)(X^2+X+1/16)\bigr]^2 .
\]
Its four distinct roots are double. This family illustrates why
root separation can become small even when the hole count is
uniformly certified.

\subsection{Points in the three holes}

The extremal example also admits a direct planar check. We show that
the points $-\omega/4$, $\omega^3=1$, belong to distinct holes.
For $|z|=r$ the real-linear map $w\mapsto 2zw+\bar w/2$ satisfies
\[
 |2zw+\bar w/2|\ge |2r-1/2|\,|w| .
\]
For $r=1/5$ and $r=3/10$ the factor is $1/10$ and $r^2<1/10$.
The map is then invertible and the inverse image of $-z^2$ has
modulus less than one. By \eqref{eq:q0}, both circles lie in
$Q(T_0)$. For $1/5\le r\le3/10$ and $\omega^3=1$, the choices
\[
 z=r\omega,\qquad w=-\frac{r^2\omega}{2r+1/2}
\]
give $|w|<1$ and $q_{T_0}((w,0),z)=0$. These three radial
segments divide the open annulus into three sectors whose boundaries
are contained in $Q(T_0)$.

At $z=-1/4$ the expression $2zw+\bar w/2$ is purely imaginary
and cannot equal $-z^2$. Simultaneously multiplying $w$ and $z$
by $\omega$ multiplies the polynomial in \eqref{eq:q0} by
$\omega^2$. Thus all three points $-\omega/4$ lie outside $Q(T_0)$.
Each lies in a different sector, and its complementary component
cannot cross the boundary of that sector.

\section{Proof of the discriminant formula}\label{sec:topology}

Return to the notation of \eqref{eq:quad}--\eqref{eq:sets} and put
\[
 \mathcal X=\{(u,z)\in B\times\CC:q(u,z)=0\}.
\]
This set is closed and $|z-s(u)|^2=|F(u)|$ on $\mathcal X$.
Compactness of $B$ therefore implies compactness of $\mathcal X$
and of its projection $\RootSet$.

Throughout this section $H_i$ denotes singular homology with
coefficients in $\Ftwo$. We use homotopy invariance, the long exact
homology sequence and the natural identification of simplicial and
singular homology on finite complexes
\cite[Chapter~2, in particular Theorems~2.10 and~2.27]{Hatcher}.
For a map $f$ write $r(f)=\rank H_1(f)$, and for an inclusion
$U\subseteq V$ abbreviate this to $r(U,V)$. We will compute the
ranks of maps between neighborhoods. This avoids any local
connectedness assumption on $\RootSet$ or $D$.

\subsection{Planar neighborhoods}

Choose a closed square $L$ containing $\RootSet$ in its interior. Let $K_i$
be the union of the closed dyadic subsquares of level $i$ meeting
$\RootSet$, starting at a level fine enough that $K_i\subseteq
\operatorname{int}L$. At any fixed level the finitely many omitted
closed squares miss $\RootSet$, so $K_i$ is a neighborhood of $\RootSet$.
The $K_i$ decrease and are eventually contained in every open
neighborhood of $\RootSet$ by the mesh bound.

\begin{lemma}\label{lem:planar}
For $m\ge i$ put $R_{mi}=r(K_m,K_i)$. Then
\begin{equation}\label{eq:ranks}
 h(\RootSet)=\sup_i\inf_{m\ge i}R_{mi}.
\end{equation}
\end{lemma}

\begin{proof}
Triangulate $L$ using the level $m$ grid and a diagonal in each
square. Both $K_m$ and $K_i$ are subcomplexes. For either such
subcomplex $K$, we identify $H_1(K)$ with the space of locally
constant $\Ftwo$-valued functions on $\CC\setminus K$ vanishing on
the unbounded component.

Indeed, every simplicial $1$-cycle in $K$ bounds a unique $2$-chain
in $L$, since $L$ is contractible and there are no $3$-simplices.
Call a simplex outside $K$ if its relative interior misses $K$.
Two cycles are homologous in $K$ exactly when their fillings have
the same coefficients on all triangles outside $K$. These
coefficients agree across each edge outside $K$ because the
boundary of the filling is supported in $K$. They vanish along
the outer boundary of $L$. Around a vertex outside $K$ all
incident triangles agree by edge adjacency. Extending by zero
off $L$ gives the required locally constant function. Conversely,
the values of such a function on triangles outside $K$, together
with zero coefficients on triangles in $K$, give a chain with
boundary supported in $K$. This proves the identification.

Using the same filling for the two complexes shows that the
inclusion acts by restricting functions from $\CC\setminus K_m$
to $\CC\setminus K_i$. The indicators of the bounded components
form a basis, since the complement is open and has finitely many
components. Nonzero restrictions of these indicators have disjoint
supports. Thus $R_{mi}$ counts the bounded components of
$\CC\setminus K_m$ meeting $\CC\setminus K_i$.

Fix $i$ and choose one point in each component of $\CC\setminus K_i$,
using a point outside $L$ for the unbounded component. For each
pair in the same component of $\CC\setminus\RootSet$, choose a polygonal
path there joining them. Such paths exist since polygonal path
components of open planar sets are open. All these finitely many
paths miss $K_m$ for large $m$, by compactness. Pairs in different
components of $\CC\setminus\RootSet$ cannot be joined in $\CC\setminus K_m$.
Consequently the nonincreasing ranks $R_{mi}$ stabilize at the
number of holes of $\RootSet$ meeting $\CC\setminus K_i$. Every finite
collection of holes is represented in this way for some $i$,
by choosing one point in each and using $\bigcap_i K_i=\RootSet$.
This proves \eqref{eq:ranks}.
\end{proof}

\subsection{Neighborhoods of the double-root parameters}

Let $d$ be the dimension of the affine hull of $B$. We triangulate
$B$ using a homeomorphism from a $d$-simplex onto $B$. To see that
this is possible when $d>0$, work in the affine hull and
translate a relative interior point to zero. If the translated
body contains a centered ball of radius $r>0$, its gauge
\[
 p(x)=\inf\{a>0:x\in aB\}
\]
is subadditive and bounded above by $\|x\|/r$. Hence it is
Lipschitz, and the radial extent in a unit direction $v$ is
$1/p(v)$ by compactness. Radial rescaling gives a homeomorphism
with the unit ball. The same argument applies to a simplex.
If $B$ is a point, take the one-vertex triangulation.

Transport successive barycentric subdivisions under this fixed
homeomorphism. On a $d$-simplex each subdivision reduces the mesh
by a factor of at most $d/(d+1)$ for $d>0$, by comparing barycenters
of nested faces. The transported meshes tend to zero by uniform
continuity.
Let $N_j$ be the union of the closed simplices at stage $j$ that
meet $D$, including all their faces. These are nested compact
neighborhoods of $D$ in $B$ and they eventually lie in every
relative open neighborhood of $D$. Each component of $N_j$ meets
$D$, since every point belongs to a simplex meeting $D$.

\begin{lemma}\label{lem:neighborhoods}
If $k_j$ is the number of components of $N_j$, then
$\sup_j k_j=k$.
\end{lemma}

\begin{proof}
We have $k_j\le k$ since each component of $D$ lies in one
component of $N_j$ and every component of $N_j$ is met.
Two points in different components of $D$ eventually belong
to different components of $N_j$. Otherwise the nested compact
connected components containing both have a connected intersection
contained in $D$. Indeed, a separation of that intersection would
give disjoint open neighborhoods of its two compact parts whose
union eventually contains the nested sets, contradicting their
connectedness. Apply the separation of pairs to a finite selection
of points from distinct components of $D$. If $D$ is empty, every
$N_j$ is empty.
\end{proof}

\subsection{Identifying the two roots over a neighborhood}

For $N=N_j$, let $Y_N$ be the quotient of $\mathcal X$ in which
the two roots over each $u\in N$ are identified. We identify no
points over distinct parameters. Write $[u,z]_N$ for the quotient
class. With $d_S(u)=\dist(u,S)$ and $d_\varnothing(u)=1$, the map
\begin{equation}\label{eq:realize}
 (u,z)\longmapsto \bigl(u,d_N(u)(z-s(u))\bigr)
\end{equation}
realizes $Y_N$ as a compact subspace of $B\times\CC$. Indeed, its
fibers are exactly the equivalence classes and $\mathcal X$ is
compact. For $N'=N_\ell$ with $\ell\ge j$ the quotient maps give
a continuous map
\[
 p_{N'N}\colon Y_{N'}\longrightarrow Y_N,\qquad
 [u,z]_{N'}\longmapsto [u,z]_N .
\]

\begin{lemma}\label{lem:transfer}
Put $a_j=\max\{0,k_j-1\}$. Then
\begin{equation}\label{eq:transfer}
 \dim H_1(Y_{N_j})=a_j,\qquad
 H_1(p_{N_\ell N_j})\ \text{is surjective for }\ell\ge j .
\end{equation}
\end{lemma}

\begin{proof}
We first describe compatible finite triangulations. Take one
further barycentric subdivision of the stage $\ell$ complex and
denote the result by $C$. Both $N'$ and $N$ are full subcomplexes
of $C$. Indeed, the vertices of a simplex of the subdivision
correspond to a chain of faces, and if all belong to a subdivided
subcomplex, the largest face belongs to that subcomplex.
Thus each simplex $\sigma$ of $C$ meets $N$ in a single face,
possibly empty or all of $\sigma$.

A simplex contained in $N$ has one lift to $Y_N$. Every other
simplex has two lifts, each homeomorphic to $\sigma$ by projection.
To construct them, note that $\sigma\setminus N$ contracts to the
barycenter along straight segments in simplex coordinates. The
function $F$ is nonvanishing there because $D\subseteq N$, so
it admits a continuous square root there by the lifting property
of the covering $v\mapsto v^2$ of $\CC\setminus\{0\}$. The graphs
of $s\pm\sqrt F$ extend in $Y_N$ over the collapsed face by
\eqref{eq:realize}, since $|\sqrt F|$ is bounded.

On a common face of two simplices, the two choices of square root
agree or differ by a sign throughout the connected part outside
$N$. Hence two lifted simplices intersect in a common face, which
can be just the collapsed subface or the empty face. Distinct lifts
of one simplex have distinct vertex sets, since fullness gives a
vertex outside $N$ whenever the simplex is not contained in $N$.
The resulting finite simplicial complex maps continuously and
bijectively to $Y_N$, hence homeomorphically by compactness.
The same construction works for $N'$. Projection to $C$ and the
map $p_{N'N}$ preserve the simplex coordinates and are simplicial.

Let $C_*$ denote simplicial chains over $\Ftwo$. There is a short
exact sequence of chain complexes
\begin{equation}\label{eq:chain}
 0\longrightarrow C_*(C,N)
 \xrightarrow{\ \tau_N\ } C_*(Y_N)
 \xrightarrow{\ \pi_N\ } C_*(C)\longrightarrow 0 .
\end{equation}
Here $\pi_N$ is projection, and $\tau_N$ sends a simplex outside
the subcomplex $N$ to the sum of its two lifts. In the boundary of
this sum, faces lying over $N$ occur twice and cancel. Thus
$\tau_N$ is a chain map on relative chains. Exactness follows
simplex by simplex from the one or two lifts. Since $C$ is
contractible, $H_2(C)=H_1(C)=0$. The long exact sequence of
\eqref{eq:chain} and that of the pair $(C,N)$ give
\begin{equation}\label{eq:relative}
 H_1(Y_N)\cong H_1(C,N)
 \cong \ker\bigl(H_0(N)\longrightarrow H_0(C)\bigr).
\end{equation}
The first isomorphism is the inverse of the map induced by
$\tau_N$. The second records the parity of the endpoints of a
relative $1$-cycle in each component of $N$. The kernel consists
of the vectors in $\Ftwo^{k_j}$ with sum zero, with the zero space
understood when $N=\varnothing$. This proves the dimension formula.

Under $p_{N'N}$ a pair of newly identified lifts cancels over $\Ftwo$.
Thus \eqref{eq:chain} for $N'$ maps to \eqref{eq:chain} for $N$
by the natural quotient on relative chains and the identity on base
chains. By naturality, under \eqref{eq:relative} the induced map
adds the coordinates of components of $N'$ lying in each component
of $N$. Every component of $N$ contains a component of $N'$ because
it meets $D\subseteq N'$. A vector of sum zero lifts by placing each
coordinate in one such component and setting the others to zero.
This proves surjectivity.
\end{proof}

\subsection{Comparison by strict sublevel sets}

For $\epsilon>0$ define
\begin{align*}
 E_\epsilon&=\{(u,z)\in B\times\CC:|q(u,z)|<\epsilon\},\\
 V_\epsilon&=\proj_z(E_\epsilon),\qquad
 W_\epsilon=\{u\in B:|F(u)|<\epsilon\}.
\end{align*}
The sets $V_\epsilon$ and $W_\epsilon$ are open neighborhoods of
$\RootSet$ in $\CC$ and of $D$ in $B$, respectively. As $\epsilon$
decreases to zero they eventually lie in every open neighborhood
of the corresponding compact set. For $W_\epsilon$ this follows
from compactness of $B$. For $V_\epsilon$ use
\[
 |z-s(u)|^2\le |F(u)|+|q(u,z)|
\]
to bound $z$ uniformly for $\epsilon\le1$. Any sequence with
residual tending to zero has a subsequence converging to a point
of $\mathcal X$.

\begin{lemma}\label{lem:projection}
Projection $E_\epsilon\to V_\epsilon$ is a homotopy equivalence.
In particular, for $0<\epsilon<\delta$,
\begin{equation}\label{eq:projection}
 r(E_\epsilon,E_\delta)=r(V_\epsilon,V_\delta).
\end{equation}
\end{lemma}

\begin{proof}
For fixed $z$ the fiber is convex by affinity of $q(\cdot,z)$.
Let $du$ be volume in the affine hull of $B$, using unit point
mass in dimension zero. A continuous section is $z\mapsto(m(z),z)$,
where
\[
 m(z)=\frac{\int_B u\,\psi(u,z)\,du}{\int_B\psi(u,z)\,du},
 \qquad
 \psi(u,z)=\max\{0,\epsilon-|q(u,z)|\}.
\]
The denominator is positive on $V_\epsilon$. Every nonempty
relatively open subset of $B$ has positive measure, as is seen by
taking convex combinations of one of its points with a small ball
in the relative interior of $B$. Continuity follows from uniform
continuity of the integrands on compact sets. The average $m(z)$
lies in $B$ by closedness and convexity. By affinity,
\[
 |q(m(z),z)|\le
 \frac{\int_B |q(u,z)|\,\psi(u,z)\,du}{\int_B\psi(u,z)\,du}
 <\epsilon .
\]
Straight segments in the fibers give a homotopy from the identity
to the section composed with the projection. The projections
commute with inclusions, proving \eqref{eq:projection}.
\end{proof}

We next compare $E_\epsilon$ with $Y_N$ over the parameter space
$B$. We give the maps explicitly because a choice of one root on
the whole of $B\setminus D$ need not be continuous.

\begin{lemma}\label{lem:comparison}
For $N=N_j$ there are continuous maps over $B$
\begin{align*}
 f_{\epsilon,N}&\colon E_\epsilon\longrightarrow Y_N
   &&\text{if } W_\epsilon\subseteq N,\\
 g_{N,\delta}&\colon Y_N\longrightarrow E_\delta
   &&\text{if } N\subseteq W_\delta .
\end{align*}
They have the following properties.
\begin{enumerate}
\item\label{it:homotopy}
If $0<\epsilon<\delta$ and $W_\epsilon\subseteq N\subseteq W_\delta$,
then $g_{N,\delta}f_{\epsilon,N}$ is homotopic to the inclusion
$E_\epsilon\hookrightarrow E_\delta$.
\item\label{it:quotient}
If $0<\delta<\epsilon$ and
$N'\subseteq W_\delta\subseteq W_\epsilon\subseteq N$ for
$N'=N_\ell$, $\ell\ge j$, then the composite
\[
 Y_{N'}\xrightarrow{g_{N',\delta}} E_\delta
 \hookrightarrow E_\epsilon\xrightarrow{f_{\epsilon,N}}Y_N
\]
is $p_{N'N}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $w=z-s(u)$ and suppress the argument $u$ of $s$ and $F$.
For $W_\epsilon\subseteq N$, send $(u,z)\in E_\epsilon$ to the
unique point over $u$ in $Y_N$ when $u\in N$. For $u\notin N$ put
\begin{equation}\label{eq:f}
 f_{\epsilon,N}(u,z)=
 \left[u,s+w\sqrt{F/w^2}\,\right]_N .
\end{equation}
Here $|w^2-F|<\epsilon\le|F|$ implies $w\ne0$ and
$\Re(w^2\bar F)>0$, so $F/w^2$ lies in the open right half-plane.
The principal square root in \eqref{eq:f} is therefore continuous
and the displayed expression gives an exact root. Continuity at
$N$ follows from \eqref{eq:realize} and boundedness of $|F|$.

For $N\subseteq W_\delta$ define
\begin{align*}
 \chi(u)&=\frac{d_N(u)}{d_N(u)+d_{B\setminus W_\delta}(u)},\\
 g_{N,\delta}([u,s+v]_N)&=(u,s+\chi(u)v),\qquad v^2=F .
\end{align*}
The disjoint closed sets $N$ and $B\setminus W_\delta$ and the
convention $d_\varnothing=1$ ensure a positive denominator.
The function $\chi$ takes values in $[0,1]$, vanishes on $N$
and equals one off $W_\delta$. Thus the map descends continuously
from $\mathcal X$ to $Y_N$. Its residual has modulus
$(1-\chi^2)|F|<\delta$, as required.

Under the assumptions in part~\ref{it:homotopy}, keep $u$ fixed
and replace $z$ by $s+w_\theta$, where $0\le\theta\le1$ and
\[
 w_\theta=
 \begin{cases}
 w\sqrt{1-\theta+\theta\chi^2 F/w^2}, & \chi>0,\\
 w\sqrt{1-\theta}, & \chi=0 .
 \end{cases}
\]
When $\chi>0$ we have $u\notin N$ and the radicand has positive
real part. Continuity at $\chi=0$ for $w\ne0$ follows from the
continuous extension of the principal square root to the closed
right half-plane. If $w=0$, then $u\in W_\epsilon$ and $\chi$
vanishes in a neighborhood of $u$. This proves continuity also
there. The endpoints give the inclusion and $g_{N,\delta}f_{\epsilon,N}$.
The identity
\[
 w_\theta^2-F=(1-\theta)(w^2-F)+\theta(\chi^2-1)F
\]
shows that the residual stays in the open disk of radius $\delta$.

For part~\ref{it:quotient}, over $N$ the target has a single point
per parameter. Outside $N$ the parameter is outside $W_\epsilon$
and hence outside $W_\delta$. The cutoff in $g_{N',\delta}$ is
then one. For the resulting exact root, $w^2=F\ne0$ and the
principal square root in \eqref{eq:f} is one. The composite
preserves this root, proving the assertion.
\end{proof}

\subsection{The two rank inequalities}

\begin{proof}[Proof of Theorem~\ref{thm:formula}]
Compactness was proved at the beginning of this section. To bound
the hole count from above, fix $i$ and choose successively $\delta>0$,
$j$, $0<\epsilon<\delta$ and $m\ge i$ so that
\[
 V_\delta\subseteq K_i,\qquad
 N_j\subseteq W_\delta,\qquad
 W_\epsilon\subseteq N_j,\qquad
 K_m\subseteq V_\epsilon .
\]
All choices are possible by the neighborhood properties proved
above. The inclusion $K_m\hookrightarrow K_i$ factors through
$V_\epsilon\hookrightarrow V_\delta$. Lemma~\ref{lem:projection}
and part~\ref{it:homotopy} of Lemma~\ref{lem:comparison} give
\[
 R_{mi}\le r(V_\epsilon,V_\delta)
 =r(E_\epsilon,E_\delta)\le\dim H_1(Y_{N_j})=a_j .
\]
By Lemma~\ref{lem:planar}, $h(\RootSet)\le\sup_j a_j$.

Conversely, fix $j$. Choose $\epsilon>0$ with
$W_\epsilon\subseteq N_j$ and then $i$ with $K_i\subseteq V_\epsilon$.
For \emph{each} $m\ge i$ choose $0<\delta<\epsilon$ with
$V_\delta\subseteq K_m$, followed by $\ell\ge j$ with
$N_\ell\subseteq W_\delta$. By part~\ref{it:quotient} of
Lemma~\ref{lem:comparison} and \eqref{eq:transfer} of Lemma~\ref{lem:transfer}, the map
\[
 Y_{N_\ell}\longrightarrow E_\delta
 \hookrightarrow E_\epsilon\longrightarrow Y_{N_j}
\]
has rank $a_j$ on $H_1$. Since
$V_\delta\subseteq K_m\subseteq K_i\subseteq V_\epsilon$, we have
\[
 a_j\le r(E_\delta,E_\epsilon)
     = r(V_\delta,V_\epsilon)\le R_{mi}.
\]
Taking the infimum over $m\ge i$ in \eqref{eq:ranks} yields
$h(\RootSet)\ge a_j$. As $j$ was arbitrary, Lemma~\ref{lem:neighborhoods}
now gives
\[
 h(\RootSet)=\sup_j a_j=\max\{0,k-1\}.
 \qedhere
\]
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

@book{BPR,
  author    = {Basu, Saugata and Pollack, Richard and Roy, Marie-Fran{\c{c}}oise},
  title     = {Algorithms in Real Algebraic Geometry},
  series    = {Algorithms and Computation in Mathematics},
  volume    = {10},
  edition   = {Second},
  publisher = {Springer},
  address   = {Berlin},
  year      = {2006},
  doi       = {10.1007/3-540-33099-2}
}

@book{Hatcher,
  author    = {Hatcher, Allen},
  title     = {Algebraic Topology},
  publisher = {Cambridge University Press},
  address   = {Cambridge},
  year      = {2002}
}

@article{JVW,
  author  = {Jacob, Birgit and Vorberg, Lukas and Wyss, Christian},
  title   = {Computing the quadratic numerical range},
  journal = {Journal of Computational and Applied Mathematics},
  volume  = {453},
  pages   = {116049},
  year    = {2025},
  doi     = {10.1016/j.cam.2024.116049}
}

@article{LMMT,
  author  = {Langer, H. and Markus, A. and Matsaev, V. and Tretter, C.},
  title   = {A new concept for block operator matrices: the quadratic numerical range},
  journal = {Linear Algebra and its Applications},
  volume  = {330},
  number  = {1--3},
  pages   = {89--112},
  year    = {2001},
  doi     = {10.1016/S0024-3795(01)00230-0}
}

@article{LR,
  author  = {Li, Chi-Kwong and Rodman, Leiba},
  title   = {Numerical range of matrix polynomials},
  journal = {SIAM Journal on Matrix Analysis and Applications},
  volume  = {15},
  number  = {4},
  pages   = {1256--1265},
  year    = {1994},
  doi     = {10.1137/S0895479893249630}
}

@misc{LT,
  author        = {Liechti, Maximilian and Tretter, Christiane},
  title         = {Holes in the quadratic numerical range ({QNR})},
  year          = {2026},
  archiveprefix = {arXiv},
  eprint        = {2612.32526},
  note          = {\href{https://arxiv.org/abs/2612.32526}{arXiv:2612.32526}}
}

@article{NP,
  author  = {Nakazato, Hiroshi and Psarrakos, Panayiotis},
  title   = {On the shape of numerical range of matrix polynomials},
  journal = {Linear Algebra and its Applications},
  volume  = {338},
  number  = {1--3},
  pages   = {105--123},
  year    = {2001},
  doi     = {10.1016/S0024-3795(01)00374-3}
}
\end{document}